\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=23mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{tealbox}{HTML}{006B69}
\definecolor{rust}{HTML}{A34421}
\definecolor{navy}{HTML}{1F3A54}
\definecolor{lightgrid}{HTML}{B7C7CE}
\usepackage[unicode,colorlinks=true,linkcolor=navy,citecolor=tealbox,
 urlcolor=tealbox,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A tight lower bound for weak epsilon-nets for axis-parallel boxes},
 pdfauthor={Chaya Keller},pdfsubject={Discrete geometry},
 pdfkeywords={weak epsilon-nets, axis-parallel boxes, piercing numbers}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ep}{\varepsilon}
\newcommand{\e}{\mathrm{e}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\Lab}{\mathcal{L}}
\newcommand{\diam}{\operatorname{diam}_{\infty}}
\newcommand{\wbox}{f_d^{\mathrm{box}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\figref}[1]{Figure~\ref{#1}}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\title{\bfseries A tight lower bound for weak \(\ep\)-nets\\[2pt]
for axis-parallel boxes}
\author{Chaya Keller\thanks{Institute for the Theory of Computing,
Faculty of Computer and Information Science,
Ben-Gurion University of the Negev, Be'er Sheva 84105, Israel, and
School of Computer Science, Ariel University, Israel.
\mbox{Email \href{mailto:chayak@bgu.ac.il}{\texttt{chayak@bgu.ac.il}}.}}}
\date{}

\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
We prove a lower bound of
\(\Omega\bigl(\ep^{-1}\log\log(1/\ep)\bigr)\) on the size of weak
\(\ep\)-nets for axis-parallel boxes in \(\R^d\) for $d\geq 3$.
This matches the upper bounds of Aronov, Ezra and Sharir in dimension three
and of Ezra in higher dimensions, determining the order of magnitude
for every fixed dimension \(d\ge 3\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(P\) be a nonempty finite set of points in \(\R^d\), and let \(0<\ep<1\).
A set \(K\subseteq\R^d\) is \emph{\(\ep\)-heavy} if
\(\abs{K\cap P}\ge\ep\abs P\). A \emph{weak \(\ep\)-net} for \(P\) with respect
to a family \(\cF\) is a finite set \(Q\subseteq\R^d\) meeting every
\(\ep\)-heavy member of \(\cF\). If we require \(Q\subseteq P\), we obtain
the more restrictive notion of a \emph{strong \(\ep\)-net}.

The weak \(\ep\)-net theorem of Alon, B\'ar\'any, F\"uredi and
Kleitman~\cite{ABFK} asserts that even for the family of \emph{all convex
sets} there is a weak \(\ep\)-net whose size depends only on \(d\) and
\(\ep\). Write \(r=1/\ep\). Chazelle et al.~\cite{CEGGSW} obtained
the general bound \(O_d(r^d\log^{c_d}r)\) for a constant \(c_d\) depending
only on \(d\).\footnote{All logarithms are natural unless a base is indicated.}
For any \(\eta>0\), Rubin~\cite{RubinPlane,RubinHigh} improved this to
\(O_\eta(r^{3/2+\eta})\) in the plane, \(O_\eta(r^{2.558+\eta})\) in
dimension three and \(o_d(r^{d-1/2})\) for \(d\ge4\).

For more restricted geometric families one can often do much better.
We consider \emph{axis-parallel boxes}, that is, Cartesian products of
intervals. Let \(\wbox(\ep)\) be the smallest integer \(k\) such that
every nonempty finite point set in \(\R^d\) has a weak \(\ep\)-net
of size at most \(k\) for boxes.

\paragraph{Strong nets.}
Since axis-parallel boxes in \(\R^d\) have VC-dimension \(2d\), the
\(\ep\)-net theorem of Haussler and Welzl~\cite{HW} gives a strong net
of size \(O_d(r\log r)\). Aronov, Ezra and
Sharir~\cite{AES} improved this bound to \(O(r\log\log r)\) for rectangles
in the plane and boxes in \(\R^3\).
Pach and Tardos~\cite[Theorems 2 and 4]{PT} proved that
\(\Omega(r\log\log r)\) points may be needed already in the plane,
and that \(\Omega(r\log r)\) points may be needed in \(\R^4\).
Embedding a point set in a coordinate subspace carries each lower bound
to all higher dimensions. Thus the order of magnitude for strong nets
was known in every fixed dimension.

\paragraph{Weak nets.}
How much can we save by choosing the points of \(Q\) anywhere in space?
The four-dimensional example of Pach and Tardos illustrates the scope of
this freedom. All the boxes used to prove their lower bound have a vertex
at the origin, so a single point pierces that entire family.
Ezra~\cite{Ezra} proved that weak nets of size \(O_d(r\log\log r)\) exist
for boxes in every fixed dimension \(d\ge4\), extending the upper bound
of~\cite{AES} for dimensions two and three.

In the plane, the question of improving the bound for weak nets was raised
by Aronov, Ezra and Sharir~\cite{AES} and by Pach and Tardos~\cite{PT}.
A recent result of Zerbib~\cite[Theorem 1]{Zerbib} settles the question.
She proved that every finite family of axis-parallel rectangles with at most
\(k\) pairwise disjoint members can be pierced by \(O(k)\) points.

To see the implication for weak nets, replace each heavy rectangle by
the bounding rectangle of the points of \(P\) it contains. This gives
a finite family of heavy rectangles, at most \(r\) of which can be
pairwise disjoint. Thus \(f_2^{\mathrm{box}}(\ep)=\Theta(r)\). The lower
bound follows by taking \(\floor r\) disjoint rectangles with one input point in each.

\paragraph{Our result.}
We show that the factor \(\log\log r\) is necessary in dimension three,
even if we restrict attention to boxes of one volume.

\begin{theorem}\label{thm:main}
There is an absolute constant \(c>0\) such that for every sufficiently
small \(\ep>0\) there are a nonempty finite set \(P\subset\R^3\) and a finite
family \(\cB\) of axis-parallel boxes of equal volume with the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All boxes in \(\cB\) contain the same number of points of \(P\),
and this number is at least \(\ep\abs P\).
\item Every set of points in \(\R^3\) meeting all members of \(\cB\)
has size at least \(c\ep^{-1}\log\log(1/\ep)\).
\end{enumerate}
\end{theorem}

For \(d>3\), embed \(P\) in the first three coordinates and replace each
\(B\in\cB\) by \(B\times[-1,1]^{d-3}\). Any piercing set for the resulting
family projects to a piercing set for \(\cB\). Together with the upper
bounds of~\cite{AES,Ezra}, this gives the following.

\begin{corollary}\label{cor:main}
For every fixed \(d\ge3\), as \(\ep\to0\),
\[
 \wbox(\ep)=\Theta_d\!\left(\frac1{\ep}\log\log\frac1{\ep}\right).
\]
\end{corollary}

Thus among dimensions \(d\ge2\), dimension three is the unique one in
which strong and weak nets for boxes have the same worst-case order of
magnitude. Table~\ref{tab:summary} summarizes the bounds.

\begin{table}[htbp]
\centering
\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Dimension & Strong nets & Weak nets\\
\midrule
\(d=2\) & \(\Theta(r\log\log r)\) & \(\Theta(r)\)\\
\(d=3\) & \(\Theta(r\log\log r)\) & \(\Theta(r\log\log r)\)\\
\(d\ge4\) & \(\Theta_d(r\log r)\) & \(\Theta_d(r\log\log r)\)\\
\bottomrule
\end{tabular*}
\caption{Worst-case minimum sizes for axis-parallel boxes, with \(r=1/\ep\).
\thmref{thm:main} supplies the lower bounds in the last two entries
of the right-hand column.}\label{tab:summary}
\end{table}

\section{Overview of the proof}\label{sec:overview}

\paragraph{What would a tight example look like?}
Suppose we could find \(n\) points and a family of boxes, each containing
exactly \(k\) of the points, such that every piercing set has size at least
\(cn\). Taking \(\ep=k/n\), we would need \(ck/\ep\) points in a weak net.
Our goal is therefore to make \(k\) of order \(\log\log n\).

There is a simple obstacle to proving such a result by counting incidences.
If we have \(M\) boxes, some input point already lies in at least \(Mk/n\)
of them. Dividing the number of boxes by the maximum number containing
one point can therefore give us at most \(n/k\). We need to understand
which boxes can be pierced \emph{together}.

\paragraph{Many partitions of the same volume (\secref{sec:profiles}).}
We represent each coordinate of a point by a word of \(m\) digits in
base \(b\). Fixing the first \(i,j,k\) digits in the three coordinates,
respectively, specifies a box. If \(i+j+k=m\), all these boxes have the
same volume. Each choice of \((i,j,k)\), called a \emph{profile}, gives
a partition into \(N=b^m\) cells. Varying the profile changes the shape
of the cells (\figref{fig:partitions}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x={(2.18cm,-.38cm)},y={(1.06cm,.82cm)},z={(0cm,1.78cm)},
 line join=round,line cap=round]
\foreach \dx/\nx/\ny/\nz/\lab in
  {0/8/1/1/{(3,0,0)},5.05/2/2/2/{(1,1,1)},10.1/1/2/4/{(0,1,2)}}{
 \begin{scope}[xshift=\dx cm]
 \fill[black!2] (0,0,0)--(1,0,0)--(1,0,1)--(0,0,1)--cycle;
 \fill[black!8] (1,0,0)--(1,1,0)--(1,1,1)--(1,0,1)--cycle;
 \fill[black!1] (0,0,1)--(1,0,1)--(1,1,1)--(0,1,1)--cycle;
 \pgfmathsetmacro{\xa}{1-1/\nx}
 \pgfmathsetmacro{\yb}{1/\ny}
 \pgfmathsetmacro{\zc}{1-1/\nz}
 \fill[tealbox!40] (\xa,0,\zc)--(1,0,\zc)--(1,0,1)--(\xa,0,1)--cycle;
 \fill[tealbox!65] (1,0,\zc)--(1,\yb,\zc)--(1,\yb,1)--(1,0,1)--cycle;
 \fill[tealbox!19] (\xa,0,1)--(1,0,1)--(1,\yb,1)--(\xa,\yb,1)--cycle;
 \foreach \a in {0,...,\nx}{
   \draw[navy,thin] ({\a/\nx},0,0)--({\a/\nx},0,1)--({\a/\nx},1,1);}
 \foreach \a in {0,...,\ny}{
   \draw[navy,thin] (0,{\a/\ny},1)--(1,{\a/\ny},1)--(1,{\a/\ny},0);}
 \foreach \a in {0,...,\nz}{
   \draw[navy,thin] (0,0,{\a/\nz})--(1,0,{\a/\nz})--(1,1,{\a/\nz});}
 \node[below] at (.75,0,-.14) {\(\lab\)};
 \end{scope}}
\end{tikzpicture}
\caption{Three partitions of a cube for \(b=2\) and \(m=3\).
The shaded cell at the same corner has volume \(1/8\) in each partition.
The three entries of a profile count digits in the three directions.}
\label{fig:partitions}
\end{figure}

Chen, Pach, Szegedy and Tardos~\cite{CPST} and Pach and Tardos~\cite{PT}
used successive exposure of random digits in related problems.

Tomon~\cite{Tomon} also used equal-volume boxes with a growing base.
The difficulty here is that a point used for piercing, which we call
a \emph{query}, may be chosen anywhere, after seeing all the input points.

\paragraph{When can a query be replaced by an input point?}
Fix a query \(q\) and an input point \(x\). Mark the profiles for which
\(q\) and \(x\) lie in the same cell. With \(k=m-i-j\), we can draw the
marked profiles in the \((i,j)\)-plane. They form the lattice points of a
triangle, possibly clipped by the domain of valid profiles. The triangle
may even consist of a single profile, in which case we speak of an
\emph{exact match}.

Divide the profiles into small blocks. If a triangle covers an entire
block, we can use its label \(x\) in place of \(q\) throughout that block.
We call \(x\) an \emph{anchor} of \(q\) on that block. If \(q\) has no
anchor there, every triangle meeting the block has to miss part of it.
Thus each match in the block lies close to the boundary of its triangle.
For each query we bound the total number of these boundary matches
over all blocks, excluding the triangles that consist of a single
profile. Those exact matches require a different argument.

\paragraph{Why exact matches are useful (\secref{sec:square}).}
Fix a block and a small set of queries. For each query with an anchor,
set aside one such anchor. Write \(R\) for the remaining labels.
We seek cells containing exactly \(t\) input points, all with labels
in \(R\). No query with an anchor can hit such a cell. We will find
a large collection of these cells in which very few admit a hit
by a query matching all \(t\) labels exactly.

Here is the useful feature of exactness. If two cells have a common
label, a single query cannot match that label exactly in both cells.
We sample a small fraction of the queries. This leaves few enough
possible samples for a union bound. It also lets us keep most of the
sampled hits while eliminating overlaps between their sets of labels
within each row of the profile square. With disjoint labels we can
bound the probability of all these hits occurring together.
A square of side \(s\) in the profile plane gives us \(s^2\)
profiles. This is where we use the third coordinate. With only two
coordinates the constraint of equal volume leaves just one free index.

\paragraph{Why use two sets of points?}
The preceding argument already yields a superlinear lower bound. But
suppose we scatter \(N\) points in the \(N\) cells of a profile.
The probability that a cell has exactly \(t\) points is roughly
\(1/(\e\,t!)\). If we take \(t\) of order \(\log\log N\), even the
union of all our partitions typically has too few such cells.
We explain this loss at the end of \secref{sec:square}.

Instead, we choose two random sets \(A\) and \(B\) and use all pairs
\((x,y)\in A\times B\) as input points. We ask for \(t\) points in a
cell \(F\) of \(A\) and \(t\) points in a cell \(C\) of \(B\).
The corresponding box contains \(t^2\) points. We can now afford
\(t\) of order \(\sqrt{\log\log n}\), which gives exactly the desired
occupancy. How can we realize the product in three dimensions?
In each coordinate we interleave long runs of digits from \(A\) with
single digits from \(B\). While reading a run of \(A\) digits we can vary
the profile in \(A\) without changing the one in \(B\)
(\secref{sec:product}).

\paragraph{The final count (\secref{sec:count}).}
Suppose a small set \(Q\) pierces every test box. Fix a cell \(C\) of
\(B\), and look at the queries whose \(B\) coordinate lies in \(C\).
Which labels of \(A\) do they represent as anchors? Call a pair \((x,C)\)
\emph{missing} if none of these queries represents \(x\).

Working one block at a time, we first fix \(x\). For many \(x\),
only a few queries represent it.
Applying the estimate of \secref{sec:square} in \(B\) shows that these
queries miss many cells \(C\). This gives many missing pairs.

Next we fix \(C\). A depth bound proved in \secref{sec:depth} ensures
that many cells \(C\) have both a large set \(R_C\) of missing labels
and few queries above them. We apply the same estimate in \(A\), with
\(R=R_C\). It gives many cells \(F\) for which the box \(F\otimes C\) cannot
be pierced using an anchor or an exact match with every label of \(F\).
The boundary occurrences are too few to account for all these boxes.
This proves the lower bound along a sequence of values of \(\ep\).
We pass to all sufficiently small \(\ep\) in \secref{sec:finish}.

\section{Profiles, matches and anchors}\label{sec:profiles}

\subsection{The word model}

For an integer \(m\ge2\), let \(b\) be the least power of two at least
\(m^{10}\), and put \(N=b^m\). Let \(\Sigma=\{0,\ldots,b-1\}\).
Our grid is \((\Sigma^m)^3\). Identifying a word with the integer that
it represents in base \(b\), we may view the grid as
\(\{0,\ldots,N-1\}^3\). A \emph{query} is any of its \(N^3\) points.

A \emph{profile} is a triple \(\sigma=(i,j,k)\) of nonnegative integers
with \(i+j+k=m\). Specifying prefixes of lengths \(i,j,k\) in the
respective coordinates defines a \emph{cell} of profile \(\sigma\).
The \(N\) cells of a profile partition the grid. A cell always carries
its profile as part of its identity. Write \(C_\sigma(q)\) for the
unique cell of profile \(\sigma\) containing \(q\).

We identify a profile with the pair \((i,j)\). A \emph{square of side
\(s\)} consists of all pairs in a product of two sets of \(s\) consecutive
integers, each pair giving a valid profile. When measuring the diameter
of a set of profiles we use all three indices. Thus
\[
 \diam U=\max_{\sigma,\sigma'\in U}
            \max_{1\le a\le3}\abs{\sigma_a-\sigma'_a}.
\]
In particular, a square of side \(s\) has diameter at most \(2(s-1)\).

Choose \(n\le N\) independent uniform grid points \(P_1,\ldots,P_n\).
The indices in \([n]=\{1,\ldots,n\}\) are their \emph{labels}. For a cell
\(C\) write \(\Lab(C)=\{x\in[n]:P_x\in C\}\). We work with labels
throughout the probabilistic argument. The probability of two coincident
points is at most \(\binom n2/N^3=O(1/N)\). All probability statements
in this and the next two sections are as \(m\to\infty\).

\subsection{The triangle associated with a query and a label}

Fix a query \(q\) and a label \(x\). Let \(a_1,a_2,a_3\) be the lengths of
the longest common prefixes of the corresponding words of \(q\) and
\(P_x\). Say that \(q\) and \(x\) \emph{match} at \(\sigma\) if
\(x\in\Lab(C_\sigma(q))\). The set of profiles at which they match is
\begin{align*}
 T_x(q)&=\{(i,j,k):i+j+k=m,\ 0\le i\le a_1,\ 0\le j\le a_2,\ 0\le k\le a_3\}\\
       &=\{(i,j):i\le a_1,\ j\le a_2,\ i+j\ge m-a_3\}
            \cap\{(i,j):i,j\ge0,\ i+j\le m\},
\end{align*}
where the indices are integers. We call \(T_x(q)\) the \emph{triangle}
of \(x\) and \(q\). Its \emph{excess} is
\[
 u_x(q)=a_1+a_2+a_3-m.
\]
Negative excess means that the triangle is empty. If \(u_x(q)=0\),
the only matching profile is \((a_1,a_2,a_3)\). We then call the match
\emph{exact}. We call a hit of a cell \(C\) by \(q\) an \emph{exact hit}
if \(u_x(q)=0\) for every \(x\in\Lab(C)\). Any other hit has a match of
positive excess with at least one label of \(C\).

For a nonempty set \(U\) of profiles, an \emph{anchor} of \(q\) on \(U\)
is a label \(x\) with \(U\subseteq T_x(q)\). In particular, if \(q\)
hits a cell whose profile is in \(U\), every anchor of \(q\) on \(U\)
is a label of that cell. See \figref{fig:triangles}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.41cm,y=.41cm]
 \foreach \shift/\mode/\lab in
   {0/0/{Exact match},5.15/1/{An anchor},10.3/2/{A partial match}}{
  \begin{scope}[xshift=\shift cm]
  \draw[-{Stealth[length=4pt]},thin] (-.55,-.54)--(9,-.54) node[right] {\(i\)};
  \draw[-{Stealth[length=4pt]},thin] (-.54,-.55)--(-.54,9) node[above] {\(j\)};
  \foreach \u in {0,4,8}{
     \node[below,font=\scriptsize] at (\u,-.52) {\(\u\)};
     \node[left,font=\scriptsize] at (-.52,\u) {\(\u\)};}
  \ifnum\mode>0
     \filldraw[fill=tealbox!9,draw=tealbox,line width=.55pt]
     (0,7)--(7,7)--(7,0)--cycle;
  \fi
  \foreach \x in {0,...,8}{\foreach \y in {0,...,8}{
    \fill[lightgrid] (\x,\y) circle[radius=1pt];
    \ifnum\mode>0
     \ifnum\x<8\ifnum\y<8\ifnum\numexpr\x+\y\relax>6
      \fill[tealbox] (\x,\y) circle[radius=1.55pt];
     \fi\fi\fi
    \fi}}
  \ifnum\mode=0
    \fill[tealbox](5,5) circle[radius=2.5pt];
    \node[above left,tealbox,fill=white,inner sep=1pt,font=\small]
      at (4.9,5.25){\((5,5)\)};
  \fi
  \ifnum\mode=1
    \draw[rust,line width=1.3pt] (3.65,3.65) rectangle (6.35,6.35);
  \fi
  \ifnum\mode=2
    \draw[rust,line width=1.3pt] (.65,2.65) rectangle (3.35,5.35);
  \fi
  \node[below,font=\small] at (4,-1.45) {\lab};
  \end{scope}}
\end{tikzpicture}
\caption{Each dot is a profile. The dark dots are matches between a
fixed query and a label. We show \(0\le i,j\le8\) for \(m=16\).
The common prefix lengths are \((5,5,6)\) on the left and \((7,7,9)\)
in the other panels. In the middle the label is an anchor on the outlined
block. On the right it matches the query at only three of the nine
profiles in the block.}\label{fig:triangles}
\end{figure}

\subsection{Controlling all boundary contributions at once}

A single triangle can be large. For instance, if \(q=P_x\), it covers
the entire set of profiles. The next lemma bounds the sum of the
excesses, which will allow us to count profiles near triangle boundaries.

\begin{lemma}\label{lem:excess}
With probability \(1-o(1)\), every query \(q\) satisfies
\[
 \sum_{x=1}^n\max\{u_x(q),0\}\le 10m.
\]
\end{lemma}

\begin{proof}
For fixed \(q,x\), the probability of any prescribed triple
\((a_1,a_2,a_3)\) is at most \(b^{-(a_1+a_2+a_3)}\).
This also holds if some \(a_i=m\). For any \(u>0\), there are at most
\((m+1)^2\) triples with sum \(m+u\). Consequently
\[
 \E b^{\max\{u_x(q),0\}/2}
 \le 1+\frac{(m+1)^2}{N}\sum_{u=1}^{2m} b^{-u/2}
 =1+O\!\left(\frac{m^2}{N\sqrt b}\right).
\]
By independence over the labels and \(n\le N\), the corresponding
moment for the sum is at most \(\exp(O(m^2/\sqrt b))\).
Markov's inequality and a union bound over \(b^{3m}\) queries
give a failure probability at most
\(b^{3m}b^{-5m}\exp(O(m^2/\sqrt b))=o(1)\).
\end{proof}

Partition any set of tested profiles into nonempty blocks \(U\).
For a query \(q\), call a tested profile \(\sigma\) \emph{exceptional for
\(q\)} if \(q\) has no anchor on the block containing \(\sigma\), but
matches some label with positive excess at \(\sigma\).
This definition depends on the partition.

\begin{lemma}\label{lem:boundary}
On the event of \lemref{lem:excess}, for any partition into blocks of
diameter at most \(h\), where \(h\ge1\) is an integer, each query has
at most \(60mh\) exceptional profiles in total.
\end{lemma}

\begin{proof}
Suppose \(\sigma=(i,j,k)\in T_x(q)\) and \(u=u_x(q)>0\).
The three nonnegative integers
\[
 a_1-i,\qquad a_2-j,\qquad a_3-k
\]
sum to \(u\). If all three were at least \(h\), then every profile
in the block of \(\sigma\) would belong to \(T_x(q)\), giving an
anchor. At most \(3h(u+1)\) triples of sum \(u\) have a coordinate
less than \(h\). Indeed, choose this coordinate, its value, and then
one of the two remaining values. Each triple determines at most one
profile, regardless of the block. Summing over the labels with positive
excess gives at most \(6h\sum_{x:u_x(q)>0}u_x(q)\le60mh\).
\end{proof}

In particular, suppose we choose one anchor for every query that has one
on a block. If a cell in this block contains none of the chosen anchors
and admits no exact hit, every query hitting it must be exceptional at
that profile. We will use this observation twice.

\section{Rich cells without exact hits}\label{sec:square}

We call a cell \emph{rich} if it contains exactly \(t\) labels. Our main
probabilistic lemma concerns a square \(S\) of profiles, a large set
\(R\) of labels and a small set \(Z\) of queries. The word \emph{small}
here refers to the number \(N\) of cells per profile. When the sample
is sparse, \(Z\) may be considerably larger than the input.

Write \(\lambda=n/N\) and let \(\delta\in(0,1]\). The parameters
\(\lambda,\delta\) and the positive integer \(t\) may depend on \(m\).
Throughout this section assume that
\begin{equation}\label{eq:conditions}
 \delta,\lambda\ge m^{-1/100},\qquad t\le m^{1/100},\qquad
 W:=t!\left(\frac4{\delta\lambda}\right)^t\le m^{1/100}.
\end{equation}
Set \(\gamma=10^{-6}\).

\begin{lemma}\label{lem:square}
With probability \(1-o(1)\) the following holds simultaneously for
every square \(S\) of side \(m^{0.78}\le s\le m^{0.85}\) with \(i\ge1\)
throughout \(S\), every \(R\subseteq[n]\) of size at least \(\delta n\),
and every set \(Z\) of at most \(\gamma\delta N\) queries.
There are at least
\[
 \frac{\delta Ns^2}{512W}
\]
rich cells \(C\) with profile in \(S\) such that
\(\Lab(C)\subseteq R\) and no query of \(Z\) hits \(C\) exactly.
\end{lemma}

The assertion allows \(R\) and \(Z\) to be chosen after seeing the
entire sample. The proof has three steps. We first count a suitable
subfamily of rich cells. We then bound the number of cells that a
much smaller set of queries can hit with disjoint sets of witnesses
within each row of \(S\). Finally, we pass from the smaller set to
\(Z\) using the uniqueness of an exact match.

\begin{proof}
Fix \(S\) and \(R\) for now. A \emph{row} of \(S\) consists of the
\(s\) profiles with a given first index \(i\).
Expose the second and third words of every label. Then expose the
first words one digit at a time, revealing the \(i\)-th digit of
all \(n\) labels together. Write \(\cF_{i-1}\) for the information
available just before that step.

\medskip
\noindent\textbf{Step 1. Counting rich cells using a fixed number of labels per parent.}
For a profile \((i,j,k)\), a \emph{parent} is given by prefixes of
lengths \((i-1,j,k)\). It has \(b\) children, one for each value of the
next digit of the first word. If a parent contains \(G\) labels in all,
of which \(g\) belong to \(R\), then both counts are known at time
\(\cF_{i-1}\).

For each fixed parent, \(G\) is binomial with mean \(\lambda b\).
By the Chernoff bound and a union bound over at most \((m+1)^2N\)
parents, with probability \(1-o(1)\) we have
\begin{equation}\label{eq:cap}
 G\le2\lambda b\qquad\text{for every parent.}
\end{equation}
Indeed \(\log N=O(m\log m)=o(\lambda b)\). We will intersect with
this event only after obtaining our estimates for fixed \(S,R\).

Put
\[
 g_0=\ceil{\delta\lambda b/2},\qquad
 \rho=\binom{g_0}{t}b^{-t}.
\]
In every parent with \(G\le2\lambda b\) and \(g\ge g_0\), mark the
\(g_0\) smallest labels belonging to \(R\) in that parent. In other
parents mark no label. The marking may depend on the profile, and is
known before the next digits are exposed. For large \(m\),
\(g_0-t+1\ge\delta\lambda b/4\), and hence
\begin{equation}\label{eq:rho}
 \rho\ge \frac1{t!}\left(\frac{\delta\lambda}{4}\right)^t=\frac1W.
\end{equation}

Count a child if its full set of labels consists of exactly \(t\)
marked labels. In particular, a counted child contains no unmarked
label. The point of marking a fixed number is that, however unevenly
the labels of \(R\) are distributed, each child of a parent with marks
has conditional probability
\begin{equation}\label{eq:mark}
 \binom{g_0}{t}b^{-t}(1-1/b)^{G-t}
       =\rho(1-1/b)^{G-t}\ge \rho/16
\end{equation}
of being counted. Here \(G\le 2b\).

Suppose that the bound on \(G\) in~\eqref{eq:cap} holds for the
parents of a row. For each profile in the row, the \(N/b\) parents
with their respective counts partition all \(n\) labels. Those
with \(g<g_0\) account for at most \((N/b)\delta\lambda b/2=\delta n/2\)
labels of \(R\). Each of the other parents contains at most \(2\lambda b\)
labels, so at least \(\delta N/(4b)\) parents have marks. By~\eqref{eq:mark},
the conditional expected number of counted cells in the row is at least
\(\rho\delta Ns/64\).

Conditionally on \(\cF_{i-1}\), the \(n\) new digits are independent.
Changing one digit affects at most two children in each of the \(s\)
profiles of the row. Call the row \emph{bad} if its parents satisfy
the bound in~\eqref{eq:cap} and fewer than \(\rho\delta Ns/128\)
cells are counted. The bounded differences inequality gives
\begin{equation}\label{eq:badrow}
 \Pr(\text{row }i\text{ is bad}\mid\cF_{i-1})
 \le \exp\!\left(-c\,\rho^2\delta^2 N^2/n\right)
\end{equation}
for an absolute constant \(c>0\). If the bound on a parent fails,
the conditional probability on the left is zero by definition.

Whether row \(i\) is bad is determined by time \(\cF_i\).
Thus for any fixed collection of rows we may multiply the bounds
in~\eqref{eq:badrow}, by conditioning successively on the histories
before those rows. Taking a union bound over the choices of at
least half the rows, the probability that at least half are bad is
at most
\[
 2^s\exp\!\left(-\frac{c\rho^2\delta^2N^2s}{2n}\right)
 \le \exp\bigl(-\Omega(Nm^{0.74})\bigr).
\]
We used \(n\le N\), \(s\ge m^{0.78}\) and
\(\rho,\delta\ge m^{-0.01}\). This bound allows a union bound over
the \(2^n\) choices of \(R\) and polynomially many squares.
Intersecting with~\eqref{eq:cap}, we conclude that with probability
\(1-o(1)\), for every admissible \(S,R\), at least
\begin{equation}\label{eq:counted}
 \rho\delta Ns^2/256
\end{equation}
cells are counted.

\medskip
\noindent\textbf{Step 2. A small sample of queries and disjoint witnesses.}
Set \(K=\floor{\gamma\delta N}\) and \(\ell=\floor{K/m}\). Fix a set
\(Z'\) of \(\ell\) queries, as well as \(S,R\). At most \(\ell s^2\)
distinct cells in \(S\) are hit by \(Z'\). We call these the candidate
cells. Their identities are fixed before any random digits are exposed.

A \emph{witness} for a candidate cell is any set of \(t\) labels
marked in its parent that enter the cell. We allow other labels in
the cell and require only agreement on the prescribed prefixes.
In particular, the existence of a witness in row \(i\) is decided by
time \(\cF_i\). Requiring an exact hit at this stage might reveal
information about later digits.

Consider any fixed collection of \(v\) candidate cells, \(v_i\) of them
in row \(i\). Given \(\cF_{i-1}\), there are at most
\(\binom{g_0}{t}^{v_i}\) ways to choose their witnesses in this row.
For any choice of pairwise disjoint witnesses, the required matches
prescribe one new digit for each of \(tv_i\) distinct labels. Thus
the conditional probability that such witnesses exist in the row is at
most \(\binom{g_0}{t}^{v_i}b^{-tv_i}=\rho^{v_i}\).
Iterating over the rows gives an upper bound of \(\rho^v\).
We impose no disjointness between witnesses in different rows.

Take \(v=\ceil{4\rho\ell s^2}\). If \(v\le\ell s^2\), the probability
that any \(v\) candidate cells admit witnesses disjoint within each
row is at most
\[
 \binom{\ell s^2}{v}\rho^v\le
 \left(\frac{\e\rho\ell s^2}{v}\right)^v\le(\e/4)^v .
\]
If \(v>\ell s^2\) the event is impossible.
There are at most \(N^{3\ell}\) choices of \(Z'\). By~\eqref{eq:conditions}
and~\eqref{eq:rho},
\[
 \rho\ell s^2=\Omega(Nm^{0.54}),\qquad
 n+\ell\log N+\log m=O(N\log m).
\]
Hence, with probability \(1-o(1)\), simultaneously for all \(S,R,Z'\),
every such collection has size at most \(4\rho\ell s^2\).

\medskip
\noindent\textbf{Step 3. Returning to the full set of queries.}
Fix a realization satisfying the conclusions of Steps 1 and 2. Let
\(Z\) be any set of at most \(K\) queries, and assign each counted
cell admitting an exact hit from \(Z\) to one query giving such a hit.
Write \(T\) for the number of assigned cells. Pad \(Z\) to \(K\)
distinct queries if necessary, without changing the assignments.

Choose \(\ell\) of the \(K\) queries uniformly without replacement and
keep every cell whose assigned query is chosen. Then discard each kept
cell sharing a label with another kept cell in the same row.
A label belongs to only one cell per profile, hence to at most \(s\)
cells in a row. Thus a given assigned cell conflicts with at most
\(t(s-1)\) others in its row.

The key point is that two conflicting cells have \emph{different}
assigned queries. Otherwise their common label and the common query
would match exactly at two distinct profiles. Conditional on choosing
the query assigned to a particular cell, the probability that the
cell is discarded is therefore at most
\[
 t(s-1)\frac{\ell-1}{K-1}\le \frac{ts}{m}=o(1).
\]
The expected number of surviving cells is at least \(T\ell/(2K)\)
for large \(m\). Their complete sets of labels give witnesses disjoint
within each row, so Step 2 bounds this number by \(4\rho\ell s^2\)
for every choice of the sample. It follows that \(T\le8\rho Ks^2\).
Subtracting from~\eqref{eq:counted}, we obtain at least
\[
 \rho\delta Ns^2(1/256-8\gamma)\ge \frac{\delta Ns^2}{512W}
\]
counted cells without an exact hit, as required.
\end{proof}

\subsection{What one set of random points already gives}\label{sec:single}

We pause to illustrate how the two lemmas work together. Take \(n=N\),
\(\delta=1/2\), \(s=\floor{m^{4/5}}\), and
\(t=\floor{10^{-3}\log m/\log\log m}\). Then
\(W=8^t t!\le m^{1/100}\) for large \(m\).
Inside the square \(1\le i,j\le\floor{m/4}\), take a disjoint array of
squares of side \(s\) covering \(\Theta(m^2)\) profiles. Use these
squares as blocks.

Fix a realization with distinct points satisfying
Lemmas~\ref{lem:boundary} and~\ref{lem:square}, and let
\(\abs Z\le\gamma N/2\). In each block remove from the full set of
labels one chosen anchor of each query that has one. At least half the
labels remain. Apply \lemref{lem:square} to these remaining labels
separately in each block. Over the whole array this gives
\(\Omega(Nm^2/W)\) rich cells that can only be hit at exceptional
profiles. By \lemref{lem:boundary} the queries together hit at most
\(O(Nms)\) such cells. Since \(Ws=o(m)\), some rich cell is missed.

Taking \(r=N/t\), this already gives a lower bound of order
\(r\log\log r/\log\log\log r\) along a sequence, with the passage
to real boxes as in \secref{sec:rounding}. Why not take \(t\) of order
\(\log m\) here? The expected number of rich cells over all profiles
is at most
\[
 \binom{m+2}{2} N \binom Nt N^{-t}\le O(m^2)N/t!.
\]
For \(t=\Theta(\log m)\) this is \(o(N)\), so with high probability
even using a separate point for each rich cell costs \(o(N)\).
This is the reason for using two sets of points in the construction
below.

\section{How many rich cells can contain one query?}\label{sec:depth}

In the product construction, a single query may lie above many rich cells
of the second factor. We need a uniform bound on this number.
A rich cell of profile \((i,j,k)\) is \emph{clean} if the longest common
prefix lengths of every two of its labels are exactly \(i,j,k\).
Equivalently, in each coordinate for which a next digit exists, the
\(t\) labels have pairwise distinct next digits.

\begin{lemma}\label{lem:depth}
Suppose \(n=N\), \(t\ge2\), and \(p:=1/t!=m^{-o(1)}\). With probability
\(1-o(1)\) the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over all profiles at most \(Nm^{-4}\) rich cells fail to be clean.
\item Every query belongs to at most \(Ctp\,m^2\) clean rich cells, for
an absolute constant \(C\).
\end{enumerate}
\end{lemma}

\begin{proof}
For fixed labels \(x\ne y\) and a fixed profile, the probability that they
belong to the same cell is \(1/N\). Conditional on this, the probability
of agreement on a further digit in some coordinate is at most \(3/b\).
The expected number of offending pairs counted with their profiles
is therefore at most
\[
 \binom N2\binom{m+2}2\frac{3}{Nb}=O(Nm^2/b).
\]
Every unclean rich cell accounts for at least one such pair.
Since \(b\ge m^{10}\), Markov's inequality proves (i).

For (ii), first work on the event of \lemref{lem:excess}. For a query
\(q\), set aside any profile where \(q\) matches a label of positive
excess and at least one of the three slacks in the proof of
\lemref{lem:boundary} is zero. The number of profiles set aside is at most
\[
 \sum_{x:u_x(q)>0}3(u_x(q)+1)\le60m.
\]
At a remaining profile, consider a clean rich cell containing \(q\).
Any label matching \(q\) with positive excess agrees with it beyond
each of the three prescribed prefixes. Two such labels would agree
with each other beyond these prefixes, contradicting cleanness.
Hence at least \(t-1\) labels of the cell match \(q\) exactly.
For distinct profiles these sets of \(t-1\) labels are disjoint.

We now bound the probability that such disjoint sets exist, without
conditioning on the event of \lemref{lem:excess}. Fix \(q\) and
\(v\) distinct profiles. For each profile choose \(t-1\) labels, disjointly
over the profiles. Requiring just that the chosen labels belong to the
prescribed cells gives, by independence and a union bound over choices,
a probability at most
\[
 \binom N{t-1}^{v} N^{-(t-1)v}
 \le \left(\frac1{(t-1)!}\right)^v=(tp)^v.
\]
Take \(v=\ceil{20tp\,m^2}\). There are at most \(2m^2\) profiles for large
\(m\). If there are at least \(v\), the union bound over profiles and
queries is at most
\[
 N^3\binom{2m^2}{v}(tp)^v
 \le N^3(\e/10)^v=o(1),
\]
since \(\log N=O(m\log m)=o(v)\). Otherwise the event is empty.
Adding back the \(O(m)\) profiles set aside for each query proves (ii).
\end{proof}

\section{The construction in three dimensions}\label{sec:product}

\subsection{Parameters and the roles of the two factors}

Let \(L\) tend to infinity through the values \((4j)^5\), for positive
integers \(j\). Set
\begin{equation}\label{eq:params}
 D=L^4,\qquad H=L^{4/5},\qquad s=D/4,\qquad
 t=\floor{10^{-3}\sqrt{\log L}},\qquad p=1/t!.
\end{equation}
We assume \(L\) is large enough that \(t\ge2\).
Take two independent samples \(A,B\) in the word model. For
\(X\in\{A,B\}\), let \(b_X\) be the least power of two at least
\(m_X^{10}\), put \(N_X=b_X^{m_X}\) and let \(\lambda_X=n_X/N_X\).
The parameters of the samples and of \lemref{lem:square} are as follows.
\begin{center}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
Sample & Word length \(m_X\) & Number of points \(n_X\) &
 \(\delta_X\) & Side of square\\
\midrule
\(A\) & \((L+1)D\) & \(\floor{\e^{-12t}N_A}\) & \(\e^{-5t}\) & \(s\)\\
\(B\) & \(L\) & \(N_B\) & \(1/2\) & \(H\)\\
\bottomrule
\end{tabular*}
\end{center}
The dense sample \(B\) allows us to use \lemref{lem:depth}.
The sparse sample \(A\) allows many queries above a given cell of \(B\).
Indeed, \lemref{lem:square} applies in \(A\) to as many as
\(\gamma\delta_A N_A\) queries, and
\[
 \frac{\gamma\delta_A N_A}{n_A}\ge \gamma\e^{7t}.
\]
This is the reason for leaving most of the \(N_A\) cells of a typical
profile empty.

Let \(W_X=t!(4/(\delta_X\lambda_X))^t\). We record the estimates
\[
 \log W_A=17t^2+O(t\log t),\qquad W_B=8^t t!,\qquad p=L^{-o(1)}.
\]
In particular, \(W_A,W_B\le L^{1/100}\) for large \(L\), since
\(17t^2\le17\cdot10^{-6}\log L\).
Also \(\lambda_A\sim\e^{-12t}\), so both samples satisfy
\eqref{eq:conditions}. The square sides are
\(s=m_A^{4/5+o(1)}\) and \(H=m_B^{4/5}\), in the required range.

We may therefore fix realizations of \(A,B\) with distinct points in each
sample, satisfying Lemmas~\ref{lem:excess}, \ref{lem:boundary}
and~\ref{lem:square} in both samples and \lemref{lem:depth} in \(B\).
From now on the argument is deterministic. We use \(A,B\) also for
their respective label sets.

\subsection{Interleaving the digits}\label{sec:interleave}

For each pair \((x,y)\in A\times B\) we form a point of a
three-dimensional integer grid. In each coordinate take the first
\(D\) digits of the word of \(x\), then the first digit of the word of
\(y\), then another \(D\) digits of \(x\), then the second digit of
\(y\), and so on. After using all \(L\) digits of \(y\), append the last
\(D\) digits of \(x\).

There are \(M=N_A N_B\) possible mixed words in one coordinate.
Number them from \(0\) to \(M-1\) in lexicographic order. This gives
an input set \(P\) of \(n_A n_B\) distinct points. Every grid query
decodes uniquely as \(q=(q_A,q_B)\) with \(q_A,q_B\) arbitrary queries
in the two factors.

A mixed prefix specifies an interval of consecutive integers. The
basic observation is that if it ends at the \((Da+u)\)-th digit from
\(A\), with \(0<u<D\), it has read exactly \(a\) digits from \(B\).
Thus the \(A\) prefix can vary while the \(B\) prefix stays fixed
(\figref{fig:digits}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.77cm,y=.63cm,font=\small]
 \foreach \n/\val in {0/1,1/2,2/3,3/4,5/5,6/6,7/7,8/8,10/9,11/10,12/11,13/12}{
   \filldraw[fill=tealbox!7,draw=tealbox!65,thin]
     (\n,0) rectangle ++(1,1);
   \node[tealbox] at (\n+.5,.5) {\(A_{\val}\)};}
 \foreach \n/\val in {4/1,9/2}{
   \filldraw[fill=rust!14,draw=rust,thin] (\n,0) rectangle ++(1,1);
   \node[rust] at (\n+.5,.5) {\(B_{\val}\)};}
 \node at (14.55,.5){\(\cdots\)};
 \draw[navy,line width=1pt] (6,-.05)--(6,1.6)--(0,1.6)--(0,1.18);
 \node[above,navy] at (3,1.6) {\(5\) digits of \(A\), \(1\) of \(B\)};
 \draw[navy,line width=1pt] (8,1.05)--(8,-.6)--(0,-.6)--(0,-.18);
 \node[below,navy] at (4,-.6) {\(7\) digits of \(A\), \(1\) of \(B\)};
\end{tikzpicture}
\caption{Two possible prefix lengths in one coordinate, illustrated for
\(D=4\). Here \(A_i\) and \(B_j\) denote individual digits. The two
prefixes end in the same run of \(A\) digits.}\label{fig:digits}
\end{figure}

\subsection{From one profile to a square of profiles}

Take the square of \(B\) profiles
\[
 \cP=\{(a_1,a_2,a_3):1\le a_1,a_2\le L/4,\ a_3=L-a_1-a_2\}.
\]
For each \(\beta=(a_1,a_2,a_3)\in\cP\), define the square of \(A\) profiles
\begin{equation}\label{eq:squares}
 S_\beta=\{(Da_1+u,Da_2+v,Da_3+D-u-v):1\le u,v\le s\}.
\end{equation}
The sum of the three indices is \((L+1)D=m_A\).
Since \(s=D/4\), all three residues \(u,v,D-u-v\) lie strictly
between \(0\) and \(D\). Thus taking the integer parts of the three
indices divided by \(D\) recovers \(\beta\). In particular, the
squares \(S_\beta\) are pairwise disjoint, and every profile in
\(S_\beta\) reads exactly the \(B\) prefixes specified by \(\beta\).

Partition \(\cP\) into squares \(J\) of side \(H\), which is possible
since \(L/(4H)=j\). For each \(J\) form one block of \(A\) profiles
\[
 U_J=\bigcup_{\beta\in J} S_\beta.
\]
The block need not be a square (\figref{fig:blocks}). We shall use
\begin{equation}\label{eq:diameters}
 \diam J\le 2H,\qquad \diam U_J\le 3DH.
\end{equation}
The second estimate follows from the first one and the fact that
the residues in~\eqref{eq:squares} vary by less than \(D\).
We will choose anchors on the entire block \(U_J\), and apply
\lemref{lem:square} separately to the squares \(S_\beta\) it contains.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=1.01cm,y=1.01cm]
  \draw[thin,lightgrid,step=1.01cm] (0,0) grid (3.005,3.005);
  \draw[navy] (0,0) rectangle (3,3);
  \foreach \x in {0,1,2}{\foreach \y in {0,1,2}{
    \fill[tealbox] (\x+.5,\y+.5) circle[radius=2pt];}}
  \fill[rust] (1.5,1.5) circle[radius=3pt];
  \node[above right,rust,inner sep=2pt] at (1.5,1.5) {\(\beta\)};
  \node[below] at (1.5,-.12) {\(B\) profiles in \(J\)};
 \end{scope}
 \draw[->,navy,thick] (3.55,1.51)--node[above] {\(\beta\mapsto S_\beta\)} (6.4,1.51);
 \begin{scope}[xshift=7cm,x=1.01cm,y=1.01cm]
  \draw[thin,lightgrid,step=1.01cm] (0,0) grid (3.005,3.005);
  \foreach \x in {0,1,2}{\foreach \y in {0,1,2}{
   \filldraw[fill=tealbox!22,draw=tealbox] (\x+.04,\y+.04) rectangle ++(.25,.25);}}
  \filldraw[fill=rust!24,draw=rust,thick] (1.04,1.04) rectangle ++(.25,.25);
  \draw[<-,rust] (1.31,1.27)--(1.60,1.61) node[above right,inner sep=1pt] {\(S_\beta\)};
  \draw[<->] (2,3.15)--node[above,font=\footnotesize] {\(D\)} (3,3.15);
  \draw[<->,tealbox] (.04,2.40)--(.29,2.40);
  \node[above,tealbox,inner sep=1pt,font=\footnotesize] at (.165,2.40) {\(s\)};
  \node[below] at (1.5,-.12) {\(A\) profiles in \(U_J\)};
 \end{scope}
\end{tikzpicture}
\caption{A \(3\times3\) portion of a block of profiles. Each dot on
the left corresponds to one small square on the right. The shaded
squares together form the corresponding portion of \(U_J\).
Both diagrams use the first two profile indices.}\label{fig:blocks}
\end{figure}

\subsection{The test boxes and rounding}\label{sec:rounding}

Let \(\cC\) be the set of clean rich \(B\) cells with profiles in \(\cP\).
For every \(C\in\cC\) of profile \(\beta\) and every rich \(A\) cell
\(F\) with profile in \(S_\beta\), take the box of mixed prefixes
specified by \(F\) and \(C\), and denote it by \(F\otimes C\).
In view of~\eqref{eq:squares}, these are indeed three prefix
intervals. For every grid query we have
\begin{equation}\label{eq:product}
 q\in F\otimes C\quad\Longleftrightarrow\quad q_A\in F
                         \quad\text{and}\quad q_B\in C .
\end{equation}
Since we took all pairs from \(A\times B\), this box contains
exactly \(t^2\) input points.

It remains to realize the grid boxes as closed boxes in \(\R^3\)
without giving real queries any extra power. Replace each integer
interval \(\{a,a+1,\ldots,b'\}\) of cardinality \(k=b'-a+1\) by
the closed interval with midpoint \((a+b')/2\) and length
\[
 k\left(1-\frac{1}{2M}\right).
\]
Since \(1\le k\le M\), this interval contains \([a,b']\) and lies
strictly inside \((a-1/2,b'+1/2)\). Rounding a real query to the nearest
integer in each coordinate preserves all its hits. Queries hitting no
box may simply be removed.

Finally, the product of the three integer interval cardinalities is
\(M^3/(N_A N_B)=M^2\), since the mixed prefixes fix a total of \(m_A\)
digits of base \(b_A\) and \(m_B\) digits of base \(b_B\).
All closed test boxes therefore have the same volume
\(M^2(1-1/(2M))^3\). The same rounding argument works for the single
alphabet in \secref{sec:single}, with \(M=N\).

\section{Counting the missing pairs}\label{sec:count}

We now prove the main estimate for the construction of
\secref{sec:product}.

\begin{proposition}\label{prop:cost}
For all sufficiently large \(L\), every piercing set for the test boxes
has more than \((\gamma/4)n_A n_B\) points.
\end{proposition}

Suppose, to the contrary, that \(Q\) pierces all the test boxes and
\begin{equation}\label{eq:small}
 \abs Q\le(\gamma/4)n_A n_B .
\end{equation}
By \secref{sec:rounding} we can take \(Q\) to consist of grid queries.
For each \(q=(q_A,q_B)\in Q\) and each block \(J\), choose an anchor
of \(q_A\) on \(U_J\) and an anchor of \(q_B\) on \(J\) whenever they
exist. If several anchors are possible, choose one and keep it fixed
throughout the block. We call them the \(A\) and \(B\) anchors of \(q\)
for \(J\).

For \(x\in A\), let \(Q_{J,x}\) be the queries of \(Q\) whose chosen
\(A\) anchor for \(J\) is \(x\). For a cell \(C\in\cC\) of profile
\(\beta\in J\), put
\[
 Q_C=\{q\in Q:q_B\in C\},\qquad
 R_C=\{x\in A:Q_{J,x}\cap Q_C=\varnothing\}.
\]
We call \((x,C)\) a \emph{missing pair} if \(x\in R_C\). The definition
of \(R_C\) uses the unique \(J\) containing \(\beta\). In particular,
\(R_C\) stays fixed as the profile in \(A\) varies over \(S_\beta\).

Why look for missing pairs? If \(\Lab(F)\subseteq R_C\), no query
with an \(A\) anchor for \(J\) can hit \(F\otimes C\). Indeed, by
\eqref{eq:product} it would belong to \(Q_C\), and its chosen anchor
would have to lie in \(\Lab(F)\), contrary to the definition of \(R_C\).
We count the missing pairs in the two orders shown in \figref{fig:pairs}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.74cm,y=.58cm,font=\small,>=Stealth]
 \fill[tealbox!10] (0,2) rectangle (7,3);
 \fill[rust!10] (4,0) rectangle (5,5);
 \foreach \x in {0,...,7} {\draw[lightgrid,thin] (\x,0)--(\x,5);}
 \foreach \y in {0,...,5} {\draw[lightgrid,thin] (0,\y)--(7,\y);}
 \draw[tealbox,thick] (0,2) rectangle (7,3);
 \draw[rust,thick] (4,0) rectangle (5,5);
 \foreach \x in {1,...,7}{
   \node[above] at (\x-.5,5.02){\(C_{\x}\)};
   \foreach \y in {1,...,5}{
   \draw[navy,line width=.5pt,fill=white] (\x-.5,5.5-\y) circle[radius=2.25pt];}}
 \foreach \y in {1,...,5}{\node[left] at (-.06,5.5-\y){\(x_{\y}\)};}
 \foreach \x/\y in {1/1,2/1,5/1,7/1,2/2,4/2,6/2,1/3,6/3,3/4,4/4,7/4,1/5,3/5,5/5,6/5}{
   \fill[navy] (\x-.5,5.5-\y) circle[radius=2.4pt];}
 \draw[tealbox,->] (7.25,2.5)--(8.3,2.5);
 \node[right,tealbox] at (8.32,2.5) {Fix \(x_3\) and vary \(C\).};
 \draw[rust,->] (4.5,-.2)--(4.5,-.87)--(8.3,-.87);
 \node[right,rust] at (8.32,-.87) {Fix \(C_5\) and vary \(x\).};
 \fill[navy] (8.95,4.7) circle[radius=2.4pt];
 \node[right] at (9.3,4.7) {represented pair};
 \draw[navy,fill=white] (8.95,3.75) circle[radius=2.25pt];
 \node[right] at (9.3,3.75) {missing pair};
\end{tikzpicture}
\caption{A schematic portion of the incidence matrix for a block \(J\).
A filled entry means that some query with \(A\) anchor \(x\) has its
\(B\) projection in \(C\). In this example \(R_{C_5}=\{x_2,x_3,x_4\}\)
among the labels shown.}\label{fig:pairs}
\end{figure}

\subsection{Fixing a label of the first factor}

We claim that
\begin{equation}\label{eq:missing}
 \sum_{C\in\cC}\abs{R_C}\ge \e^{-3t}p\,n_A N_B\abs{\cP}.
\end{equation}
Fix \(J\). Its groups \(Q_{J,x}\) are pairwise disjoint as \(x\)
varies. Since \(n_B=N_B\), by~\eqref{eq:small} at least half the labels
\(x\in A\) satisfy
\begin{equation}\label{eq:group}
 \abs{Q_{J,x}}\le \gamma N_B/2.
\end{equation}
For each such \(x\), remove from \(B\) every chosen \(B\) anchor for
\(J\) of a query in \(Q_{J,x}\). Write \(R\) for the remaining set
of at least \(N_B/2\) labels.

Apply \lemref{lem:square} in \(B\), on the square \(J\), to this \(R\)
and to the \(B\) projections of \(Q_{J,x}\). Repeated projections may
be ignored. The lemma gives at least \(N_B H^2/(1024W_B)\) rich cells
whose labels all lie in \(R\) and which admit no exact hit by these
projections. If a query of the group hits one of these cells in \(B\),
its \(B\) projection has no anchor on \(J\), since its chosen anchor
would have been removed. Thus the profile is exceptional for the
projection.

Sum over all \(J\) and all \(x\) satisfying~\eqref{eq:group}. Since
there are \(\abs{\cP}/H^2\) blocks, we have obtained at least
\[
 \frac{n_A N_B\abs{\cP}}{2048W_B}
\]
distinct pairs of labels and rich cells. To count missing pairs
we remove the following two types.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Pairs involving an unclean cell. By \lemref{lem:depth} there
are at most \(n_A N_B L^{-4}\) of these.
\item Pairs \((x,C)\) for which a query in \(Q_{J,x}\) has its
\(B\) projection in \(C\). Their number is \(O(\abs Q LH)\).
Indeed, by~\eqref{eq:diameters} and \lemref{lem:boundary} a fixed
\(q_B\) has \(O(LH)\) exceptional profiles \emph{over all blocks
together}. At each such profile there is just one cell containing
\(q_B\), and the query \(q\) belongs to at most one of the groups
\(Q_{J,x}\) for its block.
\end{enumerate}
Both losses are \(o(n_A N_B\abs{\cP}/W_B)\) by~\eqref{eq:small},
\(\abs{\cP}=L^2/16\), \(W_B=L^{o(1)}\) and \(H/L=L^{-1/5}\).
Every remaining pair is missing. Since \(1/W_B=8^{-t}p\),
\(\log 8<3\) and \(t\to\infty\), this proves~\eqref{eq:missing}.

\subsection{Fixing a cell of the second factor}

We need cells \(C\) for which \(R_C\) is large enough and \(Q_C\)
is small enough to apply \lemref{lem:square} in \(A\). By
\lemref{lem:depth},
\begin{equation}\label{eq:incidence}
 \sum_{C\in\cC}\abs{Q_C}=O(tpL^2\abs Q),\qquad
 \abs{\cC}=O(pL^2 N_B).
\end{equation}
For the first estimate, apply the depth bound to the \(B\) projection
of each query. For the second, apply it to the \(N_B\) input points
of \(B\) themselves and divide by \(t\), since each cell contains
exactly \(t\) of these points.

Keep the cells in
\[
 \cC'=\{C\in\cC:\abs{R_C}\ge\delta_A n_A
                   \ \text{and}\ \abs{Q_C}\le\gamma\delta_A N_A\}.
\]
The cells failing the first condition contribute at most
\(\delta_A n_A\abs{\cC}\) to the sum in~\eqref{eq:missing}.
The number failing the second condition is at most
\(\sum_C\abs{Q_C}/(\gamma\delta_A N_A)\), and each contributes at most
\(n_A\). Thus by~\eqref{eq:incidence} and~\eqref{eq:small},
\begin{align*}
 \sum_{C\in\cC\setminus\cC'}\abs{R_C}
 &\le \delta_A n_A\abs{\cC}
     +\frac{n_A}{\gamma\delta_A N_A}\sum_{C\in\cC}\abs{Q_C}\\
 &=O\!\left(\delta_A+\frac{t\lambda_A}{\delta_A}\right)
                  p\,n_A N_B L^2\\
 &=o\!\left(\e^{-3t}p\,n_A N_B L^2\right).
\end{align*}
In the last step we used \(\delta_A=\e^{-5t}\) and
\(\lambda_A\le\e^{-12t}\). Here the low density of \(A\) is essential.
Since \(\abs{R_C}\le n_A\), we conclude from~\eqref{eq:missing} that
\begin{equation}\label{eq:survive}
 \abs{\cC'}\ge c_1\e^{-3t}p\,N_B L^2
\end{equation}
for an absolute constant \(c_1>0\).

Fix \(C\in\cC'\) with profile \(\beta\in J\). Apply
\lemref{lem:square} in \(A\) to the square \(S_\beta\), the label set
\(R_C\), and the \(A\) projections of \(Q_C\). We obtain at least
\(\delta_A N_A s^2/(512W_A)\) rich cells \(F\) whose labels all belong
to \(R_C\) and which admit no exact hit from these projections.
Every \(F\otimes C\) is a test box. Hence some \(q\in Q_C\) has
\(q_A\in F\). As observed at the start of this section, \(q_A\) cannot
have an anchor on \(U_J\). Its hit is not exact, so the profile of
\(F\) must be exceptional for \(q_A\) with respect to the blocks \(U_J\).

How many of these boxes can we charge to a single query and a single
exceptional \(A\) profile? The profile determines \(\beta\), since
the \(S_\beta\) are disjoint. The query then determines both the
cell \(C\) of profile \(\beta\) containing \(q_B\) and the cell \(F\)
of the given \(A\) profile containing \(q_A\). Thus at most one box
is charged to this query at this profile.

By \lemref{lem:boundary} and~\eqref{eq:diameters} each query has at
most \(180m_A DH\) exceptional \(A\) profiles. Together with
\eqref{eq:survive}, this gives
\begin{equation}\label{eq:end}
 c_1\e^{-3t}p\,N_B L^2\,\frac{\delta_A N_A s^2}{512W_A}
 \le 180\abs Q m_A DH .
\end{equation}
Using \(s=D/4\), \(m_A=(L+1)D\) and~\eqref{eq:small}, the ratio of
the right-hand side to the left-hand side is at most
\[
 O\!\left(W_A\,\frac{\lambda_A\e^{3t}}{\delta_A p}\,\frac HL\right)
 \le L^{1/100-1/5+o(1)}=o(1).
\]
Indeed, \(\lambda_A\e^{3t}/\delta_A\le\e^{-4t}\),
\(p^{-1}=L^{o(1)}\) and \(W_A\le L^{1/100}\).
This contradicts~\eqref{eq:end} and proves Proposition~\ref{prop:cost}.
\hfill\(\square\)

\section{Completing the proof}\label{sec:finish}

\begin{proof}[Proof of \thmref{thm:main}]
For each sufficiently large admissible \(L\), write
\(n(L)=n_A n_B\) and \(r_L=n(L)/t^2\), with \(t\) as in~\eqref{eq:params}.
Our test boxes have equal volume and contain precisely \(t^2\) points
each. By Proposition~\ref{prop:cost}, piercing them requires
\(\Omega(n(L))\) points. Now
\[
 \log n(L)=m_A\log b_A+m_B\log b_B-12t+o(1)
           =\Theta(L^5\log L).
\]
It follows that \(\log\log r_L=5\log L+O(\log\log L)\), so that
\(t^2=\Theta(\log\log r_L)\). This gives the required lower bound
when \(r=r_L\).

For arbitrary sufficiently large \(r=1/\ep\), take the last
\(L=(4j)^5\) for which \(r_L\le r\). For the next admissible value
\(L'=(4(j+1))^5\) we have \(r<r_{L'}\) and \(L'/L\to1\).
Consequently \(t^2=\Theta(\log\log r)\) still holds.

Place \(k=\floor{r/r_L}\) translated copies of the entire construction
in pairwise disjoint cubes, each containing the points and the test
boxes of its copy. All boxes still have the same volume, and each
contains exactly \(t^2=n(L)/r_L\ge k n(L)/r\) input points.
The piercing costs of the copies add. Since \(k\ge r/(2r_L)\),
the number of points needed is at least
\[
 \frac{\gamma}{4}k n(L)
 \ge\frac{\gamma}{8}r t^2
 =\Omega(r\log\log r).
 \qedhere
\]
\end{proof}

\paragraph{Fractional piercing.}
For a finite family \(\cB\) of boxes, write \(\tau(\cB)\) for its
piercing number and \(\tau^*(\cB)\) for the minimum total weight
of a nonnegative weighting of finitely many points that assigns
weight at least one to each box. A consequence of~\cite{AES,Ezra},
recorded by Chudnovsky, Spirkl and Zerbib~\cite[Theorem 11]{CSZ},
is that
\[
 \tau(\cB)=O_d\bigl(\tau^*(\cB)\log\log(4+\tau^*(\cB))\bigr).
\]
The examples above show that this bound is tight already in \(\R^3\).
Indeed, in one copy put weight \(1/t^2\) on each input point.
Then \(\tau^*(\cB)\le r_L\) while
\(\tau(\cB)=\Omega(r_L\log\log r_L)\). The upper bound implies
\(\tau^*(\cB)=\Omega(r_L)\), so along these examples
\(\tau(\cB)/\tau^*(\cB)=\Theta(\log\log\tau^*(\cB))\).

\clearpage
\phantomsection

\section*{AI disclosure}
\addcontentsline{toc}{section}{AI disclosure}
The author used OpenAI's ChatGPT extensively in developing the two-scale
construction and the probabilistic arguments. In particular, ChatGPT
proposed the unweighted proof of the uniform estimate in \secref{sec:square}.
ChatGPT also helped check the arguments and the references, drafted the
manuscript, and produced the figures.

\end{document}